\documentclass[11pt]{amsart}
\usepackage[margin=1.15in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage{url}
\usepackage{xurl}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\hypersetup{pdftitle={Mixed boundary data for convex cores of hyperbolic 3-manifolds},pdfauthor={Tejasvi Singh Tomar}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\T}{\mathcal{T}}
\newcommand{\ML}{\mathcal{ML}}
\newcommand{\CC}{\mathcal{CC}}
\newcommand{\F}{\mathcal{F}}
\newcommand{\I}{\mathrm{I}}
\newcommand{\II}{\mathrm{II}}
\newcommand{\III}{\mathrm{III}}
\newcommand{\LL}{\mathsf{L}}
\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\id}{id}
\DeclareMathOperator{\Hess}{Hess}

\DeclareMathOperator{\inj}{inj}

\title{Mixed boundary data for convex cores of hyperbolic 3-manifolds}
\author{Tejasvi Singh Tomar}
\date{}
\numberwithin{equation}{section}
\begin{document}
\begin{abstract}
Let $M$ be a compact $3$-manifold with boundary whose interior carries convex co-compact hyperbolic metrics. On every boundary component we prescribe one of three data: the conformal structure at infinity, the induced metric on the boundary of the convex core, or the bending lamination. We prove that these data determine the hyperbolic metric up to isotopy, where the Fuchsian case has to be excluded if only bending laminations are prescribed. For metrics only and for laminations only these are theorems of Dular and Schlenker, whose infinitesimal rigidity theorem is used in the proof. The new ingredient is a minimum principle: among all convex co-compact metrics, the sum of the dual volume of the convex core and of half the length of a fixed bending lamination is minimal at the metric with this bending lamination. If the boundary of $M$ is compressible, the proof uses a sharp bound for the total mean curvature of convex surfaces in terms of the short curves that bound discs.
\end{abstract}
\maketitle
\section{Introduction}\label{sec:intro}

\subsection{Results}\label{sec:results}
Let $M$ be a compact, connected, oriented $3$-manifold with non-empty boundary, whose interior admits a complete convex co-compact hyperbolic metric. We assume that all boundary components have genus at least two. We denote by $\CC$ the space of convex co-compact hyperbolic metrics on the interior of $M$ up to isotopy. By the theorem of Ahlfors and Bers it is parametrized by the conformal structure at infinity $c(g)\in\T$, where $\T$ is the Teichm\"uller space of $\partial M$, that is, the product of the Teichm\"uller spaces of the components.

The convex core $C(g)$ of $g\in\CC$ is the smallest non-empty geodesically convex subset. If it has interior points, its boundary is homeomorphic to $\partial M$. It carries a hyperbolic metric $m(g)\in\T$ and is bent along a measured lamination $b(g)\in\ML$, where $\ML$ is the space of measured laminations on $\partial M$. Otherwise $C(g)$ is a totally geodesic surface, and we call $g$ \emph{Fuchsian} and write $g\in\F$. In this case $m(g)$ is the hyperbolic metric induced on the two sides of $C(g)$, that is, the limit of the metrics on the boundaries of its $\eps$-neighbourhoods for $\eps\to0$. If the boundary of $M$ is incompressible, then $M$ is an interval bundle over the closed surface $C(g)$, and $b(g)=0$. If the boundary of $M$ is compressible, then $C(g)$ has a non-empty geodesic boundary, along which $b(g)$ has weight $\pi$; see~\cite[p.~1016]{BO04}. In this case $M$ is an interval bundle over $C(g)$, and $\partial M$ is connected.

Thurston conjectured that $g$ is determined by $m(g)$ and, if it is not Fuchsian, by $b(g)$. Both statements were proved recently by Dular and Schlenker~\cite{DS24,DS26}. For laminations Dular extended the theorem to geometrically finite metrics~\cite{Dul26}. We consider the case in which different data are prescribed on different components.

\begin{theorem}\label{thm:main}
Let the set of components of $\partial M$ be the disjoint union of sets $I$, $J$ and $K$. If $g,g'\in\CC$ have the same conformal structure at infinity on $I$, the same induced metric on the boundary of the convex core on $J$ and the same bending lamination on $K$, then $g=g'$ or $I=J=\emptyset$ and $g,g'\in\F$.
\end{theorem}

For $M=S\times[0,1]$ these are questions of Mess~\cite[end of Sec.~7]{Mes07}, who asked about the three pairs of different data and also about the pairs of metrics and of laminations. For the conformal structure and the lamination, uniqueness is due to Dular~\cite[Thm.~6.1]{Dul25}, and the other two pairs are treated in~\cite[Thm.~13.1]{TomR}. Mesbah asked the question for the metric and the lamination again and proved uniqueness near the Fuchsian locus~\cite[Question~0.2 and Cor.~6.18]{Mes23}. For manifolds with incompressible boundary, Lecuire~\cite{Lec06} considered a lamination on some components and either conformal structures or metrics on the other ones. Lecuire proved that a metric with these data exists if every closed leaf of the lamination has weight less than $\pi$ and if there is $\eta>0$ such that the lamination has intersection number at least $\eta$ with the boundary of every essential annulus or M\"obius band whose boundary lies in $K$. The same note announces similar existence results for compressible boundary, and it proves uniqueness for conformal structures and laminations that are supported on closed curves~\cite[Lemma~2.2]{Lec06}. For metrics of curvature greater than $-1$ and third fundamental forms on the boundary of convex domains, in place of $m$ and $b$, the theorem that corresponds to Theorem~\ref{thm:main} is due to Chen and Schlenker~\cite[Thm.~1.6]{CS22} if the boundary is incompressible.

If $K=\emptyset$, every combination of data is realized, and we obtain another parametrization of $\CC$ by Teichm\"uller space.

\begin{theorem}\label{thm:param}
Let $I\sqcup J$ be the set of components of $\partial M$. The map that sends $g\in\CC$ to the conformal structure at infinity on $I$ and the induced metric on the boundary of the convex core on $J$ is a homeomorphism from $\CC$ onto $\T$. It restricts to a $C^1$ diffeomorphism from $\CC\setminus\F$ onto its image.
\end{theorem}

For $I=\emptyset$ this is~\cite[Thms.~1.1 and~1.2]{DS26}. For $M=S\times[0,1]$ with a conformal structure on one side and a metric on the other side, existence is~\cite[Thm.~1.5]{CS22}, and the theorem is~\cite[Thm.~13.1]{TomR}.

Theorem~\ref{thm:main} has an infinitesimal version.

\begin{theorem}\label{thm:infinitesimal}
Let $g\in\CC\setminus\F$, and let $I\sqcup J\sqcup K$ be the set of boundary components. A non-zero tangent vector of $\CC$ at $g$ does not preserve at the same time the conformal structure at infinity on $I$, the metric $m$ on $J$ and the bending lamination $b$ on $K$ to first order.
\end{theorem}

Here $b$ is preserved to first order if its one-sided derivative in the sense of Bonahon~\cite{Bon98} vanishes; see Lemma~\ref{lem:splitting}(a).

If only metrics or only laminations are prescribed, this is again due to Dular and Schlenker~\cite[Thms.~1.2 and~1.3]{DS26}. The main result of theirs that we use in the proofs of Theorems~\ref{thm:main}--\ref{thm:infinitesimal} is that the differential of $g\mapsto m(g)$ is injective at every $g\in\CC\setminus\F$. This is the infinitesimal part of~\cite[Thm.~1.2]{DS26}, and its proof does not use the global uniqueness. For $I=\emptyset$ no other result of~\cite{DS24,DS26} on uniqueness is needed. Thus we obtain another proof of the uniqueness theorems of Dular and Schlenker, starting from the infinitesimal one. From~\cite{TomR} we use the description of tangent vectors of $\CC$ by the variations of $m$ and $b$ (Lemma~\ref{lem:splitting}) and, if $I\ne\emptyset$, an inequality for the projective structure of one end (Lemma~\ref{lem:conformal}).

\subsection{A minimum principle}\label{sec:introminimum}
For $m\in\T$ and $b\in\ML$ let $L_b(m)$ be the length of $b$ in the metric $m$. The dual volume of the convex core is
\[
V^*(g)=V(C(g))-\tfrac12L_{b(g)}(m(g)),
\]
where $V$ is the hyperbolic volume; see~\cite{KS09,Maz21}.

\begin{theorem}\label{thm:minimum}
Let $g_0\in\CC$. Then for all $g\in\CC$
\begin{equation}\label{eq:minimum}
V^*(g)+\tfrac12L_{b(g_0)}(m(g))\ \ge\ V^*(g_0)+\tfrac12L_{b(g_0)}(m(g_0)).
\end{equation}
Equality holds if and only if $g=g_0$, or both metrics are Fuchsian and $b(g)=b(g_0)$.
\end{theorem}

For incompressible boundary the last condition is satisfied for all Fuchsian metrics. The right side is the volume of $C(g_0)$. If we add~\eqref{eq:minimum} and the inequality in which $g$ and $g_0$ are exchanged, the volumes cancel, and it follows that
\begin{equation}\label{eq:monotone}
L_{b(g)}(m(g_0))+L_{b(g_0)}(m(g))\ \ge\ L_{b(g)}(m(g))+L_{b(g_0)}(m(g_0)).
\end{equation}
Theorem~\ref{thm:main} for $I=\emptyset$ is a direct consequence of~\eqref{eq:monotone}. If $g$ and $g_0$ have the same metric on $J$ and the same lamination on $K$, then every component contributes equally to the two sides. Thus equality holds in~\eqref{eq:monotone} and in~\eqref{eq:minimum}, and Theorem~\ref{thm:minimum} applies.

Special cases of~\eqref{eq:minimum} are known. If $g$ and $g_0$ are bent along curves of the same system of disjoint simple closed curves, then it expresses that the volume of the convex core is a concave function of the bending angles. This was proved by Choi and Series~\cite[Cor.~6.10]{ChS06}, from the results of Hodgson and Kerckhoff~\cite{HK98} on cone-manifolds. If $b(g_0)=0$, then it says that $V^*(g)\ge V^*(g_0)$, which follows from theorems of Storm~\cite{Sto07} and Mazzoli~\cite[Thm.~A]{Maz21b}; see also~\cite[Lemma~4.6]{KS08} for quasi-Fuchsian manifolds. McCormick~\cite{McC26} compares the dual volumes of Riemannian metrics with a lower bound for the scalar curvature that have the same boundary metric.

\subsection{Idea of the proof}\label{sec:idea}
To prove the minimum principle we replace the convex core by the convex domain $N_k(g)$ that is bounded by surfaces of constant curvature $k\in(-1,0)$. Let $\I_k$ and $\III_k$ be the first and the third fundamental form of its boundary. The length of the bending lamination is replaced by the functional $\LL(h,h^*)$ that Labourie associates to two metrics of constant curvature. By the Schl\"afli formula the critical points of
\[
g\longmapsto V^*(N_k(g))+\tfrac12\LL(\I_k(g),\III_k(g_0))
\]
are the metrics with $\III_k(g)=\III_k(g_0)$. By a theorem of Schlenker~\cite{Sch06} there is only one, namely $g_0$. The function has its minimum at $g_0$ if it is proper. For incompressible boundary this holds because the total mean curvature of the boundary of $N_k(g)$ is bounded by a constant that depends only on $\partial M$, for $k\le-\frac12$. For compressible boundary the surface can have long thin necks around closed geodesics $c$ that bound discs in $M$. We show in Proposition~\ref{prop:meancurvature} that the total mean curvature of such a neck of length $W_c$ is at most $2\pi W_c$, up to a bounded error. On the other hand, the contribution of the neck to $\LL$ is at least $\ell W_c$, where $\ell$ is the length of $c$ in $\III_k(g_0)$, and $\ell>2\pi$ by~\cite{Sch06}. Hence the function is proper also in this case. In the limit $k\to-1$ we use the convergence of the values only, and no uniform estimate of derivatives is needed. That the minimum remains unique in the limit is shown with the mountain pass theorem: a second minimum would lead to a second critical point for $k$ close to $-1$.

The second derivative of the left side of~\eqref{eq:minimum} at $g_0$ is a quadratic form that pairs the variation of $m$ with that of $b$. It appeared for quasi-Fuchsian manifolds in~\cite[Sec.~13]{TomR}, where its sign was found by a computation near the Fuchsian locus. Such a point is not available for other manifolds. By the minimum principle the form is semidefinite, and by the rigidity theorem of Dular and Schlenker it is non-degenerate. It is thus definite, and it vanishes if on every component the variation of $m$ or that of $b$ is zero. This proves Theorem~\ref{thm:infinitesimal} for $I=\emptyset$. On the components in $I$ the form has the opposite sign. To pass to the global statement, we first prove the theorem for surfaces of constant curvature in place of the convex core (Theorem~\ref{thm:smoothmixed}). Here a version of the minimum principle for domains with smooth and pleated boundary components gives the infinitesimal rigidity. Theorem~\ref{thm:main} then follows for $k\to-1$ by a degree argument.

\subsection{Further remarks}\label{sec:furtherintro}
Mesbah~\cite[Question~0.1]{Mes23} asked for uniqueness if one boundary component of a convex domain in a quasi-Fuchsian manifold carries a given metric of curvature greater than $-1$, or a given third fundamental form, and the other component is bent along a given lamination. In Section~\ref{sec:constant} we obtain this for metrics of constant curvature.

At the metric with totally geodesic boundary of an acylindrical manifold, the value of the quadratic form in Section~\ref{sec:form} on the variation $w$ of the conformal structure is a negative multiple of $|w|^2-|w_1|^2$ for the Weil--Petersson norm, where $w_1$ is the image of $w$ under the derivative of the skinning map. It is negative definite by the convexity of the renormalized volume at this metric, which was proved by Moroianu~\cite{Mor17} and by Vargas Pallete~\cite{VP16}, who also showed that the derivative of the skinning map is self-adjoint at this point and has its eigenvalues in $(-1,1)$.
\section{Convex domains bounded by surfaces of constant curvature}\label{sec:prelim}

\subsection{The surfaces of constant curvature}\label{sec:ksurfaces}
Let $k\in(-1,0)$ and put $k^*=k/(k+1)$. By Labourie~\cite{Lab91} the complement of $C(g)$, $g\in\CC$, is foliated by closed surfaces of constant curvature, and there is a unique convex domain $N_k(g)$ that contains $C(g)$ and whose boundary $S_k(g)$ has the constant curvature $k$. Let $B$ be its shape operator, which is positive definite, and let $\I_k$, $\II_k$ and $\III_k$ be the three fundamental forms. By the Gauss equation $\det B=k+1$, and $\III_k=\I_k(B\cdot,B\cdot)$ has the constant curvature $k^*$. The surfaces are identified with $\partial M$ up to isotopy, and we regard $\I_k(g)$ and $\III_k(g)$ as points of $\T$ after rescaling. We use the following theorems of Labourie and Schlenker.

\begin{theorem}[{\cite{Lab92}, \cite[Thms.~0.1 and~0.2 and Lemma~6.1]{Sch06}}]\label{thm:smooth}
The map $\I_k\colon\CC\to\T$ is a diffeomorphism, and the map $\III_k$ is injective on $\CC$. The same holds if different constants $k$ are chosen for the components of $\partial M$.
\end{theorem}

For $k\to-1$ we have $\I_k(g)\to m(g)$ in $\T$, and for every closed curve $a$ on $\partial M$ the length of $a$ in $\III_k(g)$ converges to $i(b(g),a)$, in both cases uniformly for $g$ in compact subsets of $\CC$; see~\cite[Lemma~2.3]{DS24} for the third fundamental forms, and~\cite[Lemma~13.8]{TomR} and~\cite[Lemma~5.3]{DS26} for the metrics. The surface $S_k(g)$ lies in the neighbourhood of $C(g)$ of radius $\Delta(k)=\operatorname{artanh}\sqrt{k+1}$, which tends to $0$ for $k\to-1$. To see this, let $x\in S_k(g)$ have the maximal distance $d$ from $C(g)$. In the universal cover let $p$ be the point of the convex hull that is nearest to $x$, and let $Q$ be the half-space that contains the convex hull and whose boundary is orthogonal at $p$ to the segment from $p$ to $x$. Then $S_k(g)$ lies in the neighbourhood of $Q$ of radius $d$ and touches its boundary at $x$. This boundary has the principal curvatures $\tanh d$. Hence $B\ge\tanh d$ at $x$, and $k+1=\det B\ge\tanh^2d$. The surfaces at a constant distance from $C(g)$ have inside $N_k(g)$ at most the area of $S_k(g)$, because their points are images of points of $S_k(g)$ under the projection to the convex set that they bound, and this projection does not increase areas. Hence
\begin{equation}\label{eq:volumes}
0\le V(N_k(g))-V(C(g))\le\Delta(k)\,\frac{2\pi|\chi(\partial M)|}{|k|},
\end{equation}
and $V(N_k(g))\to V(C(g))$ uniformly in $g$. In particular, $V(C(g))$ is a continuous function of $g$. We write $H=\tr B$ for the mean curvature.

\subsection{Labourie's functional}\label{sec:labourie}
Let $h$ and $h^*$ be metrics of constant curvature $k$ and $k^*$ on $\partial M$. By~\cite{Lab92b} there are a unique metric $h^*_1$ isotopic to $h^*$ and a unique positive definite self-adjoint operator $B$ that satisfies the Codazzi equation for $h$, such that $h_1^*=h(B\cdot,B\cdot)$. We put
\[
\LL(h,h^*)=\int_{\partial M}\tr(B)\,da_h .
\]
It depends only on the points of $\T$ defined by $h$ and $h^*$. If $h=\I_k(g)$ and $h^*=\III_k(g)$, then $B$ is the shape operator of $S_k(g)$. After rescaling $h$ and $h^*$ to curvature $-1$ this is, up to the factor $(k+1)^{1/2}/|k|$, the functional $F$ in~\cite[Sec.~1]{BMS15}. We write $\LL'(h,h^*)$ for the derivative with respect to the first variable. The dual volume of $N_k=N_k(g)$ is
\[
V^*(N_k)=V(N_k)-\tfrac12\int_{S_k}H\,da .
\]

\begin{lemma}\label{lem:variation}
Let $h'$ be a variation of $h$ through metrics of curvature $k$ and let $\I'$ be the variation of $\I_k$ in a direction $v\in T_g\CC$. Then
\[
\LL'(h,h^*)(h')=-\frac12\int\langle h',h(B\cdot,\cdot)-\tr(B)h\rangle\,da_h,\qquad dV^*(N_k)(v)=-\frac12\LL'(\I_k,\III_k)(\I').
\]
\end{lemma}
\begin{proof}
This is contained in~\cite[Lemma~3.6 and Thm.~3.7]{Maz24}. We include the short proof. We have $\tr B=\tr\sqrt{h^{-1}h^*_1}$. If $h^*_1$ is kept fixed as a tensor and $X=h^{-1}h'$, then the derivative of $B^2=h^{-1}h_1^*$ is $-XB^2$, and hence $(\tr B)'=-\frac12\tr(XB)$. With $(da_h)'=\frac12\tr(X)da_h$ this gives the first formula. When $h$ varies, $h_1^*$ is changed by an isotopy. Instead we may change $h'$ by a Lie derivative $\mathcal L_Yh$, and its pairing with $h(B\cdot,\cdot)-\tr(B)h$ is zero, since this tensor is divergence-free by the Codazzi equation. For the second formula we use the Schl\"afli formula $dV(v)=\frac12\int(H'+\frac12\langle\I',\II\rangle)\,da$ of Rivin and Schlenker~\cite{RS99}, which gives
\[
dV^*(N_k)(v)=\frac14\int\langle\I',\II-H\I\rangle\,da .\qedhere
\]
\end{proof}

\begin{lemma}\label{lem:injective}
Let $h$ have curvature $k$ and let $h_1^*,h_2^*$ have curvature $k^*$. If $\LL'(h,h^*_1)=\LL'(h,h_2^*)$ on $T_h\T$, then $h_1^*$ and $h_2^*$ are isotopic.
\end{lemma}
\begin{proof}
This is~\cite[Prop.~1.10]{BMS15}. We give a proof, since we need it also in an infinitesimal form. Let $B_1,B_2$ be the operators of $h_1^*,h_2^*$ and $E=B_1-B_2$. By Lemma~\ref{lem:variation} the tensor $h(E\cdot,\cdot)-\tr(E)h$ is orthogonal to all variations of $h$ through metrics of curvature $k$, that is, to the kernel of the linearized curvature operator $h'\mapsto K'(h')$. The image of the adjoint operator is closed, and therefore there is a function $f$ with
\[
\tr(E)\,h-h(E\cdot,\cdot)=\Hess f-(\Delta f)h-kfh .
\]
Taking traces we obtain $h(E\cdot,\cdot)=\Hess p+kp\,h$ with $p=-f$. If $p$ has a positive maximum, then $E$ is negative definite there. Then $0<B_1<B_2$ at this point, and $\det B_1<\det B_2$, whereas both determinants are equal to $k+1$. Hence $p\le0$, and in the same way $p\ge0$. Thus $E=0$.
\end{proof}

\begin{remark}\label{rem:linear}
The same argument shows the following. If $B'$ is a variation of $B$ through Codazzi operators with determinant $k+1$ for a fixed metric $h$, and if the corresponding variation of $\LL'(h,\cdot)$ is zero, then $B'=\Hess p+kp\id$ and $\tr(\operatorname{adj}(B)B')=0$. At a positive maximum of $p$ the operator $B'$ is negative definite, in contradiction to the last equation. Hence $B'=0$.
\end{remark}

\begin{lemma}\label{lem:Lproper}
For fixed $h^*$ the function $h\mapsto\LL(h,h^*)$ is proper on $\T$.
\end{lemma}
\begin{proof}
This is contained in~\cite[Prop.~1.2]{BMS15}. All terms belonging to the components of $\partial M$ are positive, and it suffices to consider one component.
\end{proof}

\subsection{The total mean curvature}\label{sec:totalmean}

\begin{lemma}\label{lem:monotonedual}
Let $K\subset D$ be compact convex bodies with interior points in $\mathbb H^3$. The total mean curvature of $\partial K$ is at most that of $\partial D$.
\end{lemma}
\begin{proof}
We may assume that $\partial K$ and $\partial D$ are smooth and strictly convex and that $K$ lies in the interior of $D$. The general case follows by approximation of $D$ from outside and of $K$ inside these bodies, because the total mean curvature is given by one of the curvature measures of convex bodies, which are locally determined and depend continuously on the body for the Hausdorff distance; see~\cite[Thm.~2.7]{Koh91} for the definition and~\cite[Thm.~3]{Ver19} for the continuity. Strictly convex means here that the second fundamental form is positive definite. The monotonicity of the dual volume, which we use in the proof, is also contained in~\cite[Prop.~2.6]{Maz21}, and the lemma is derived from it in~\cite[proof of Lemma~4.6]{DS26}. In the projective model the Minkowski combinations $(1-t)K+tD$, $0\le t\le1$, are convex bodies with smooth and strictly convex boundary, which increase with $t$. Let $f\ge0$ be the normal speed of the boundary. The derivative of the dual volume $V-\frac12\int H$ is $-\int f\det(B)\,da\le0$, by $H'=-\Delta f-f\tr(B^2)+2f$ and $(da)'=fH\,da$. Hence $V^*(K)\ge V^*(D)$, and
\[
\frac12\int_{\partial K}H\,da=V(K)-V^*(K)\le V(D)-V^*(D)=\frac12\int_{\partial D}H\,da .\qedhere
\]
\end{proof}

For a ball $D$ of radius $r$ the total mean curvature is $4\pi\sinh(2r)$. For the neighbourhood of radius $r$ of a segment of length $\lambda$ it is $2\pi\cosh(2r)\lambda+4\pi\sinh(2r)$.

If the boundary of $M$ is incompressible, then the total mean curvature of $S_k(g)$ is bounded for $k\in(-1,-\frac12]$ by a constant that depends only on $\partial M$; see~\cite[Remark~4.7]{DS26}, where also a bound in terms of the injectivity radius is mentioned for compressible boundary. Proposition~\ref{prop:meancurvature} gives an explicit form with the constant $2\pi$, which we need below. For compressible boundary the total mean curvature can be large, because $S_k(g)$ may have long thin necks. A \emph{meridian} is a simple closed curve on $\partial M$ that bounds a disc in $M$ and is not contractible on $\partial M$. Let $h$ be a metric of curvature $k\in(-1,-\frac12]$ on $\partial M$, and let $c$ be a simple closed geodesic of length $\ell(c)$. The set of the points at distance less than $\frac12W_c$ from $c$ with
\[
W_c=\frac2{|k|^{1/2}}\,\mathrm{arsinh}\frac1{\sinh(|k|^{1/2}\ell(c)/2)}
\]
is an annulus, the collar of $c$, and disjoint geodesics have disjoint collars. We call a meridian \emph{short} for $h$ if its geodesic has length at most $1$. The short meridians have disjoint geodesics.

\begin{proposition}\label{prop:meancurvature}
There is a universal constant $c_0$ such that for all $g\in\CC$, all $k\in(-1,-\frac12]$ and every component $S$ of $S_k(g)$
\begin{equation}\label{eq:meancurvature}
\int_SH\,da\le2\pi\sum_cW_c+c_0|\chi(S)| ,
\end{equation}
where the sum is over the short meridians $c$ of $\I_k(g)$ on $S$.
\end{proposition}
\begin{proof}
Let $\widetilde N\subset\mathbb H^3$ be the closed convex set that covers $N_k(g)$ and let $\widetilde S\subset\partial\widetilde N$ be a component of the preimage of $S$.

We first consider the collar of a short meridian $c$. Since $c$ is contractible in $M$, the collar is isometric to an annulus $A\subset\widetilde S$. Let $t$ be the distance to the nearer end of the collar and let $a=|k|^{1/2}\ge2^{-1/2}$. The equidistant curves of $c$ at the ends of the collar have the length $\ell(c)\coth(a\ell(c)/2)\le2/a+\ell(c)<4$, and the one at distance $t$ from the end has at most the length $\varrho(t)=8e^{-at}\le8e^{-t/\sqrt2}$.

Let $A'\subset A$ be the closed annulus between two equidistant curves $c_1$ and $c_2$ at distance $\lambda\le1$ from each other, and suppose that all equidistant curves in $A'$ have length at most $\varrho\le1$. Choose $p\in c_1$ and $q\in c_2$ and let $\gamma\subset\widetilde N$ be the segment from $p$ to $q$. Its length is at most $\lambda+\varrho$. We claim that every point $x\in A'$ has distance at most $\varrho/2$ from $\gamma$. By continuity we may assume that $x$ lies on an equidistant curve $c'$ between $c_1$ and $c_2$. In the projective model the closure of $\widetilde N$ is a compact convex body, whose boundary sphere $\Sigma$ consists of $\partial\widetilde N$ and of the limit set. The curve $c'$ is the core of an annulus in $\Sigma$ and separates $p$ from $q$. Since $\partial\widetilde N$ is strictly convex, the interior of $\gamma$ lies in the interior of $\widetilde N$. The radial projection from the midpoint of $\gamma$ maps the closure of $\widetilde N$ without $\gamma$ to $\Sigma\setminus\{p,q\}$, where $c'$ is not contractible. The union of the segments from $x$ to the points of $c'$ is the image of a disc in $\widetilde N$ with boundary $c'$. It therefore meets $\gamma$, and all its points have distance at most $\varrho/2$ from $x$. This proves the claim.

Hence the interior of $A'$ is a part of the boundary of the convex body $\widetilde N\cap D$, where $D$ is the neighbourhood of $\gamma$ of radius $\varrho$. The total mean curvature of the boundary of a convex body is the integral of a non-negative measure that is locally determined by the boundary. By Lemma~\ref{lem:monotonedual}
\[
\int_{A'}H\,da\le2\pi\cosh(2\varrho)(\lambda+\varrho)+4\pi\sinh(2\varrho)\le2\pi\lambda+C_1\varrho
\]
with a universal constant $C_1$. Let $\varrho(t_0)=1$, and suppose that the part $\{t\ge t_0\}$ of $A$ is not empty. Starting from its two ends we divide it by equidistant curves into annuli of width $1$ and one annulus of width at most $1$ in the middle. The corresponding numbers $\varrho$ decay geometrically towards $c$, and it follows that $H$ has at most the integral $2\pi W_c+C_2$ over this part.

It remains to estimate the integral of $H$ over the complement $S'$ of these parts in $S$. For $x\in\widetilde S$ let $\inj(x)$ be the injectivity radius of $\widetilde S$ and $r(x)=\frac12\min(1,\inj(x))$. The disc of radius $r(x)$ around $x$ in $\widetilde S$ lies in the ball of the same radius in $\mathbb H^3$, and the integral of $H$ over it is at most $4\pi\sinh(2r(x))\le16\pi r(x)$ by Lemma~\ref{lem:monotonedual}. We multiply by $r(x)^{-2}$ and integrate over the points $x$ of $S$ whose distance from $S'$ is at most $\frac13$. If $d(x,y)\le\frac23r(y)$, then $|r(x)-r(y)|\le\frac13r(y)$ and $d(x,y)\le r(x)$. Hence the left side is at least
\[
\int_{S'}H(y)\,\pi\bigl(\tfrac23r(y)\bigr)^2\bigl(\tfrac43r(y)\bigr)^{-2}da=\frac\pi4\int_{S'}H\,da ,
\]
and the right side is at most $16\pi\int r^{-1}da$. The function $r$ is bounded from below by a universal constant on the domain of integration. In fact, suppose that $\inj(x)$ is small. Then there is a short loop at the projection of $x$ to $S$ that is contractible in $M$ but not on $S$. It is homotopic to a multiple of a simple closed geodesic of length less than $1$, and its base point lies deep in the collar of this geodesic, uniformly for $k\in(-1,-\frac12]$. Since $\pi_1(M)$ has no torsion, this geodesic is contractible in $M$, and by Dehn's lemma it is a meridian. The area of $S$ is $2\pi|\chi(S)|/|k|\le4\pi|\chi(S)|$, and $S$ contains at most $\frac32|\chi(S)|$ disjoint simple closed geodesics. This proves~\eqref{eq:meancurvature}.
\end{proof}

The proof shows that the bound holds for every component separately, so that different constants $k$ may be chosen for the components of $\partial M$. For a fixed $k\in(-\frac12,0)$ it holds with a constant $c_0$ that depends on $k$. The constant $2\pi$ cannot be improved; see Remark~\ref{rem:sharp}. In the limit $k\to-1$ it gives a bound for the length of the bending lamination on every component $S$ of $\partial M$, which will be used in Section~\ref{sec:general}:
\begin{equation}\label{eq:bendingbound}
L_{b(g)|_S}(m(g)|_S)\le2\pi\sum_cW_c+c_0|\chi(S)| .
\end{equation}
Here the sum is over the meridians $c$ on $S$ of length at most $1$ in the metric $m(g)$, and $W_c$ is the width of the collar for $k=-1$. In fact, the left side of~\eqref{eq:meancurvature} converges to that of~\eqref{eq:bendingbound} by Lemma~\ref{lem:limit} below. The metrics $\I_k(g)$ converge in $\T$, so that only finitely many curves are short for some $k$ close to $-1$, and their lengths converge. Hence a meridian that is short for $\I_{k_j}(g)$ for a sequence $k_j\to-1$ has length at most $1$ in $m(g)$, and $W_c$ depends continuously on $k$ and the length. For $k=-1$ such estimates are known. The first bounds, from above and from below, are due to Bridgeman and Canary~\cite{BC05}. Schlenker and Witten determined the leading term for short meridians~\cite[Lemma~A.16 and Thm.~A.15]{SW22}, and the proof of~\cite[Thm.~4.16]{Gio25} contains an estimate with a bounded error, in terms of the conformal structure at infinity. We need the bound for the surfaces of constant curvature $k>-1$, with the same constant $2\pi$.

\begin{proposition}\label{prop:lower}
Let $h$ and $h^*$ be metrics on $\partial M$ of curvature $k$ and $k^*$, and let $c_1,\dots,c_q$ be disjoint simple closed geodesics of $h$. Then
\[
\LL(h,h^*)\ge\sum_{i=1}^q\ell_{h^*}(c_i)\,W_{c_i} .
\]
\end{proposition}
\begin{proof}
Let $B$ and $h_1^*=h(B\cdot,B\cdot)$ be as in Section~\ref{sec:labourie}, and let $c_{i,s}$ be the equidistant curve of $c_i$ at the signed distance $s$ in the collar. If $e$ is a unit tangent vector of $c_{i,s}$, then $\tr B$ is at least the $h$-norm of $Be$, which is the $h_1^*$-norm of $e$. Hence the integral of $\tr B$ over the collar is at least the integral of the $h_1^*$-lengths of the curves $c_{i,s}$ over $s$, and each of these lengths is at least $\ell_{h^*}(c_i)$.
\end{proof}

\begin{remark}\label{rem:sharp}
Let $g$ be Fuchsian and let the boundary of $M$ be compressible. If a simple geodesic arc of length $d$ on $C(g)$ is orthogonal to the boundary at both ends, then the double of the arc is a closed geodesic $c$ of $m(g)$ of length $2d$, which is a meridian. The curves of $b(g)$ have weight $\pi$ and cross $c$ orthogonally at two points. No other part of these curves enters the collar. Otherwise a lift of such a curve to the hyperbolic plane would come closer than $\frac12W_c$ to a lift $\tilde c$ of $c$ without crossing it. Its orthogonal projection to $\tilde c$ would be longer than $\ell(c)$, and the lift would cross its image under the translation along $\tilde c$ by $\ell(c)$. This is impossible for a simple geodesic. Hence the length of $b(g)$ in the collar of $c$ is $2\pi W_c$, for $k=-1$, and $i(b(g),c)=2\pi$.
\end{remark}
\section{The minimum principle}\label{sec:minimum}

\subsection{The minimum for domains of constant curvature}\label{sec:minimumk}
Fix $g_0\in\CC$ and $k\in(-1,-\frac12]$, and consider the smooth function
\[
\Phi_k(g)=V^*(N_k(g))+\tfrac12\LL(\I_k(g),\III_k(g_0)),\qquad g\in\CC .
\]

\begin{proposition}\label{prop:minimumk}
We have $\Phi_k(g)\ge\Phi_k(g_0)$ for all $g\in\CC$, with equality only for $g=g_0$.
\end{proposition}
\begin{proof}
By Lemma~\ref{lem:variation}, for $v\in T_g\CC$
\begin{equation}\label{eq:dPhi}
d\Phi_k(v)=\tfrac12\bigl(\LL'(\I_k(g),\III_k(g_0))-\LL'(\I_k(g),\III_k(g))\bigr)(\I_k'(v)).
\end{equation}
Since $\I_k$ is a diffeomorphism, $\I_k'(v)$ is an arbitrary element of $T\T$. If $g$ is a critical point, then $\III_k(g)=\III_k(g_0)$ by Lemma~\ref{lem:injective}, and $g=g_0$ by Theorem~\ref{thm:smooth}.

It remains to show that $\Phi_k$ is bounded from below and proper. By~\cite[Thm.~0.2]{Sch06} the closed geodesics of $\III_k(g_0)$ that are contractible in $M$ are longer than $2\pi$. Since the length spectrum of a metric is discrete, there is $\mu>2\pi$ such that $\ell_{\III_k(g_0)}(c)\ge\mu$ for all meridians $c$. Let $\vartheta\in(0,1)$ be defined by $(1-\vartheta)\mu=\frac12(\mu+2\pi)$. We write $\LL=\vartheta\LL+(1-\vartheta)\LL$ and apply Proposition~\ref{prop:lower} to the second summand and to the short meridians of $\I_k(g)$. With $V(N_k(g))\ge0$ and~\eqref{eq:meancurvature} we obtain
\begin{equation}\label{eq:properness}
\Phi_k(g)\ge\frac\vartheta2\,\LL(\I_k(g),\III_k(g_0))+\frac{\mu-2\pi}4\sum_cW_c-\frac{c_0}2|\chi(\partial M)| .
\end{equation}
The first summand is a proper function of $g$ by Lemma~\ref{lem:Lproper}, because $\I_k$ is a homeomorphism from $\CC$ onto $\T$. Therefore $\Phi_k$ has a minimum, and it is the only critical point $g_0$.
\end{proof}

\subsection{The limit}\label{sec:limit}

\begin{lemma}\label{lem:limit}
Let $k_j\to-1$, and let $h_j$ and $h_j^*$ be metrics on $\partial M$ of curvature $k_j$ and $k_j^*$. If $h_j$ converges in $\T$ to $m$ and if the length spectra of $h_j^*$ converge to $i(b,\cdot)$ with $b\in\ML$, then $\LL(h_j,h_j^*)\to L_b(m)$.
\end{lemma}
\begin{proof}
We consider one component $S$ of $\partial M$, write $m$ and $b$ for their restrictions to $S$, and omit the index $j$. If $b\ne0$, the statement is~\cite[Prop.~2.6]{Maz24}, which is based on~\cite[Prop.~6.2]{BMS13}. There the metrics $h_j^*$ have to converge to a point of Thurston's boundary of $\T$, and the case $b=0$ is not included.

Let $b=0$. Let $\hat h$ and $\hat h^*$ be the hyperbolic metrics that are homothetic to $h$ and $h^*$, and let $j(\hat h,\hat h^*)$ be the functional $\LL$ for hyperbolic metrics, where $\det B=1$. Then
\[
\LL(h,h^*)=\eps|k|^{-1/2}j(\hat h,\hat h^*),\qquad\eps^2=\frac{k+1}{|k|},
\]
and $\eps$ times the $\hat h^*$-length of every closed curve tends to $0$. For a conformal structure $c$ on $S$ and a hyperbolic metric $h'$ let $E(c,h')$ be the minimum of the energy $\frac12\int|df|^2$ of the maps $f\colon(S,c)\to(S,h')$ homotopic to the identity. Then
\[
j(\hat h,\hat h^*)=\min_c\bigl(E(c,\hat h)+E(c,\hat h^*)\bigr).
\]
Indeed, by~\cite[Lemma~8.7]{BMS15} the minimum is attained at the conformal structure of $\hat h+\hat h_1^*$ with $\hat h_1^*=\hat h(B\cdot,B\cdot)$ isotopic to $\hat h^*$. There the identity is harmonic for both metrics, and the sum of the two energies is the area of $\hat h+\hat h^*_1$. This is the integral of $\det(1+B^2)^{1/2}=\tr B$.

Let $f\colon(S,\hat h)\to(S,\hat h^*)$ be the harmonic diffeomorphism isotopic to the identity, and let $s_1,s_2$ be the singular values of its differential. If $c$ is the conformal structure of $\hat h+f^*\hat h^*$, then the sum of the energies of $\id\colon(S,c)\to(S,\hat h)$ and $f\colon(S,c)\to(S,\hat h^*)$ is the area of $\hat h+f^*\hat h^*$. Therefore
\[
j(\hat h,\hat h^*)\le\int\bigl((1+s_1^2)(1+s_2^2)\bigr)^{1/2}da\le\int(1+s_1+s_2+s_1s_2)\,da=4\pi|\chi(S)|+\int(s_1+s_2)\,da ,
\]
where $da$ is the area element of $\hat h$. Let $\Lambda$ be the infimum of the Lipschitz constants of the maps $(S,\hat h)\to(S,\hat h^*)$ homotopic to the identity. The energy $\frac12\int(s_1^2+s_2^2)\,da$ of $f$ is at most $2\pi|\chi(S)|\Lambda^2$, and by the Cauchy--Schwarz inequality the last integral is at most $4\pi|\chi(S)|\Lambda$.

It remains to show $\eps\Lambda\to0$. By Thurston~\cite[Thm.~8.5]{Thu98} $\Lambda$ is the supremum of the quotients of the $\hat h^*$-length and the $\hat h$-length of closed curves. Let $a_1,\dots,a_q$ be closed curves that fill $S$. For geodesic currents $\nu$ and $a$ on $S$ the quotient $i(\nu,a)/\bigl(\ell_{\hat h}(a)\sum_ri(\nu,a_r)\bigr)$ is defined for $\nu,a\ne0$, continuous in $\nu$, $a$ and $\hat h$, and invariant under scaling of $\nu$ and $a$. The space of projective currents is compact~\cite{Bon88}, and $\hat h$ stays in a compact set. The quotient is therefore bounded by a constant $C$. For the Liouville current $\nu$ of $\hat h^*$ this means $\Lambda\le C\sum_r\ell_{\hat h^*}(a_r)$. Hence $\eps\Lambda\to0$ and $\eps j(\hat h,\hat h^*)\to0$.
\end{proof}

By the uniform convergence in Section~\ref{sec:ksurfaces} the lemma applies to $h_j=\I_{k_j}(g_j)$ and to $h_j^*=\III_{k_j}(g_0)$ or $h_j^*=\III_{k_j}(g_j)$ for every sequence $g_j\to g$ in $\CC$. Since $\LL(\I_k(g),\III_k(g))$ is the total mean curvature of $S_k(g)$, we obtain together with~\eqref{eq:volumes}
\begin{equation}\label{eq:sequences}
V^*(N_{k_j}(g_j))\to V^*(g),\qquad\LL(\I_{k_j}(g_j),\III_{k_j}(g_0))\to L_{b(g_0)}(m(g)).
\end{equation}

\begin{proof}[Proof of the inequality in Theorem~\ref{thm:minimum}]
Let $\Phi(g)=V^*(g)+\frac12L_{b(g_0)}(m(g))$. By~\eqref{eq:sequences} we have $\Phi_k\to\Phi$ for $k\to-1$, uniformly on compact subsets of $\CC$. Hence $\Phi(g)\ge\Phi(g_0)$ follows from $\Phi_k(g)\ge\Phi_k(g_0)$. The number $\mu$ in the proof of Proposition~\ref{prop:minimumk} may tend to $2\pi$ for $k\to-1$. This does not matter, since the properness is used only for fixed $k$.
\end{proof}

The case of equality is treated in Section~\ref{sec:direct}. Apart from the convergence statements quoted in Section~\ref{sec:ksurfaces}, the inequality does not depend on~\cite{DS24,DS26}. If the boundary is incompressible, there are no meridians, and $\Phi_k(g)\ge-\frac{c_0}2|\chi(\partial M)|+\frac12\LL(\I_k(g),\III_k(g_0))$ is an immediate consequence of~\eqref{eq:meancurvature}.
\section{The second derivative}\label{sec:form}

We describe the quadratic form of~\cite[Sec.~13]{TomR} for several boundary components.

\subsection{Pleated surfaces and tangent vectors}\label{sec:tangent}
Let $S$ be a component of $\partial M$ with the orientation of the boundary at infinity. Let $\mathcal P_S$ be the space of complex projective structures on $S$, $\mathcal R_S$ the space of conjugacy classes of their holonomy representations, and $\omega_{\C}$ the holomorphic symplectic form of Goldman~\cite{Gol84} on $\mathcal R_S$, whose restriction to the Teichm\"uller space $\T_S$ is a multiple $\omega$ of the Weil--Petersson form. The space $\mathcal P_S$ is parametrized by Thurston's coordinates $(m,b)\in\T_S\times\ML_S$, and the holonomy map $\mathcal P_S\to\mathcal R_S$ is a local biholomorphism. We define left earthquakes on $S$ by the opposite orientation of $S$, and we normalize $\omega$ such that $\omega(e_l,\cdot)=dL_l$, where $e_l$ is the infinitesimal left earthquake along $l\in\ML_S$. Bonahon~\cite{Bon98} showed that $m\colon\mathcal P_S\to\T_S$ is a $C^1$ map and that $b$ has one-sided directional derivatives. The following is~\cite[Lemma~13.3]{TomR}.

\begin{lemma}\label{lem:splitting}
Let $Z\in\mathcal P_S$ have the coordinates $(m,b)$. There is an injective $\R$-linear map $A\colon T_m\T_S\to T_Z\mathcal P_S$ with $T_Z\mathcal P_S=A(T_m\T_S)\oplus iA(T_m\T_S)$ such that for $v=Au+iAt$ and $v'=Au'+iAt'$ the following holds.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The derivative of $m$ in the direction $v$ is $u$, and that of $b$ is zero if and only if $t=0$. In particular, $t(v)=-u(iv)$.
\item $\omega_{\C}(v,v')=\omega(u,u')-\omega(t,t')+i(\omega(u,t')+\omega(t,u'))$.
\end{enumerate}
\end{lemma}

An element $g\in\CC$ defines a projective structure on every component $S$, with the coordinates $m(g)|_S$ and $b(g)|_S$. We regard $T_g\CC$ as a complex vector space, by the theorem of Ahlfors and Bers. Its elements define tangent vectors of the spaces $\mathcal P_S$, and we collect the components $u$ and $t$ for all $S$ in vectors $u(v),t(v)\in T_{m(g)}\T$. The forms $\omega$ on the $\T_S$ define a symplectic form on $\T$, which we also call $\omega$. Let
\[
G_g(v,v')=\omega(t(v),u(v')),\qquad v,v'\in T_g\CC .
\]

\begin{lemma}\label{lem:G}
The form $G_g$ is symmetric, satisfies $G_g(iv,iv')=G_g(v,v')$ and depends continuously on $g$. If $g\notin\F$, it is non-degenerate.
\end{lemma}
\begin{proof}
The image of $T_g\CC$ in the sum of the spaces $T\mathcal R_S$ is isotropic for the sum of the forms $\omega_{\C}$. For incompressible boundary this is~\cite[Thm.~4.3]{Lou15}; see also~\cite[Thm.~1.5]{KS09}. The proof applies in general. The image consists of restrictions to $\partial M$ of classes in $H^1(M;\mathrm{Ad}\,\rho)$, where $\rho$ is the holonomy of $g$, and the sum of the forms $\omega_{\C}$ on two such classes is the evaluation of their cup product on the fundamental class of $\partial M$. It vanishes because this class is zero in $H_2(M)$. By Lemma~\ref{lem:splitting}(b) the imaginary part gives $\omega(u(v),t(v'))+\omega(t(v),u(v'))=0$, and this is the symmetry. Since $t(iv)=u(v)$ and $u(iv)=-t(v)$, we have $G_g(iv,iv')=G_g(v',v)$. The form is continuous because $m$ is of class $C^1$ and $t(v)=-u(iv)$. If $g\notin\F$, then $v\mapsto u(v)$ is an isomorphism from $T_g\CC$ onto $T_{m(g)}\T$ by the theorem of Dular and Schlenker~\cite[Thm.~1.2]{DS26}. The same holds for $v\mapsto t(v)$. If $G_g(v',v)=0$ for all $v'$, then $u(v)=0$, because $\omega$ is non-degenerate, and hence $v=0$.
\end{proof}

\subsection{The sign}\label{sec:sign}

\begin{lemma}\label{lem:hessian}
Let $g_0\in\CC$ and $\Phi(g)=V^*(g)+\frac12L_{b(g_0)}(m(g))$. The function $\Phi$ is of class $C^1$, $g_0$ is a critical point, and $d\Phi$ is differentiable at $g_0$ with
\[
\Hess\Phi(g_0)(v,v')=-\tfrac12G_{g_0}(v,v').
\]
\end{lemma}
\begin{proof}
The dual version of Bonahon's Schl\"afli formula says $dV^*=-\frac12dL_{b(g)}\circ dm$ at $g$; see~\cite{KS09,Maz21}. Thus
\begin{equation}\label{eq:dPhicore}
d\Phi_g=-\tfrac12\bigl(\Theta(g)-\Theta_0(g)\bigr)\circ dm_g,\qquad\Theta(g)=dL_{b(g)}(m(g)),\quad\Theta_0(g)=dL_{b(g_0)}(m(g)).
\end{equation}
The map $T^*\T_S\to\mathcal P_S$ that sends $dL_b(m)$ to the projective structure with the coordinates $(m,b)$ is of class $C^1$ by~\cite[Lemma~1.1]{KS09}, and by~\cite[Thm.~1.2]{KS09} it is symplectic up to a factor. Hence its differential is invertible, and the inverse map $(m,b)\mapsto dL_b(m)$ is also of class $C^1$. Therefore $\Theta$ is of class $C^1$, and so is $\Theta_0$, since $L_{b(g_0)}$ is analytic~\cite{Ker85}. The difference vanishes at $g_0$, and $dm$ is continuous. Hence $d\Phi$ is differentiable at $g_0$, and the Hessian is $-\frac12(\Theta-\Theta_0)'\circ dm$, where the derivative of $\Theta-\Theta_0$ at $g_0$ is a well-defined element of $T^*\T$.

Let $v\in T_{g_0}\CC$ with $v=Au+iAt$ on every component. The vector $Au$ is tangent to structures with constant $b$ and gives the same contribution to $\Theta$ and $\Theta_0$. The function $\Theta_0$ depends only on $m$, and its derivative in the direction $iAt$ is zero. By formula~(5) in the proof of~\cite[Lemma~1.1]{KS09} the derivative of $\Theta$ in the direction $iAt$ is a universal multiple of $\omega(t,\cdot)$, for every $t$. The factor does not depend on the point of $\mathcal P_S$, and it is $1$. To see this, take any point $(m,b)$ of $\mathcal P_S$ with $b\ne0$ and consider the path $(m,(1+s)b)$. Its tangent vector has $t=e_b$, and $dL_{(1+s)b}=dL_b+s\,\omega(e_b,\cdot)$. Hence $(\Theta-\Theta_0)'(v)(u(v'))=\omega(t(v),u(v'))$.
\end{proof}

\begin{proposition}\label{prop:definite}
The form $G_g$ is negative definite for every $g\in\CC\setminus\F$.
\end{proposition}
\begin{proof}
The subset $\F$ of $\CC$ is closed, since it is the zero set of the continuous function $g\mapsto V(C(g))$. If it is not empty, it is a countable union of submanifolds of codimension at least $3$. Indeed, there are only countably many isotopy classes of interval bundle structures on $M$, and for a given class an element of $\F$ is determined by a hyperbolic structure on the surface $\Sigma$ that is its convex core, which may be non-orientable and may have a geodesic boundary. The deformation space of these structures has dimension $3|\chi(\Sigma)|$, and the dimension of $\CC$ is $3|\chi(\partial M)|=6|\chi(\Sigma)|$. A closed set of this kind has Hausdorff codimension greater than $1$ and does not separate the connected manifold $\CC$. Hence $\CC\setminus\F$ is connected. By Lemma~\ref{lem:G} the signature of $G_g$ is constant on this set, and it is enough to find one $g_0\in\CC\setminus\F$ for which $G_{g_0}$ is negative semidefinite. By Lemma~\ref{lem:hessian} this holds if $\Phi$ has a minimum at $g_0$. This is the case for all $g_0$ by~\eqref{eq:minimum}.
\end{proof}
\section{Domains with smooth and pleated boundary components}\label{sec:domains}

We extend the minimum principle to domains some of whose boundary components are smooth. Let the set of components of $\partial M$ be the disjoint union of $L$ and $R$, and fix $\kappa\in(-1,0)$. For $g\in\CC$ let $N^L_\kappa(g)$ be the convex domain that is bounded by the surfaces of constant curvature $\kappa$ facing the components in $L$ and by the boundary components of the convex core facing those in $R$. We define its dual volume $W(g)$ as the volume minus half the total mean curvature on $L$ and minus half the length of the bending lamination on $R$. We write $\LL_L$ for the sum of the functionals $\LL$ over the components in $L$, and
\[
P(g,g')=\tfrac12\LL_L(\I_\kappa(g),\III_\kappa(g'))+\tfrac12L_{b(g')|_R}(m(g)|_R).
\]

\begin{proposition}\label{prop:domains}
Let $g_0\in\CC$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The function $\Phi^L(g)=W(g)+P(g,g_0)$ on $\CC$ has a minimum at $g_0$.
\item The function $W$ is of class $C^1$, and at $g$
\begin{equation}\label{eq:dPhiJ}
\begin{aligned}
d\Phi^L(v')={}&-\tfrac12\bigl(\LL_L'(\I_\kappa(g),\III_\kappa(g))-\LL_L'(\I_\kappa(g),\III_\kappa(g_0))\bigr)(\I_\kappa'(v')|_L)\\
&-\tfrac12\bigl(dL_{b(g)|_R}-dL_{b(g_0)|_R}\bigr)(u(v')|_R).
\end{aligned}
\end{equation}
\item The second derivative of $\Phi^L$ at $g_0$ is $-\frac12G^L$ with
\[
G^L(v,v')=D_v(\I_\kappa'(v')|_L)+\omega(t(v)|_R,u(v')|_R),
\]
where $D_v$ is the derivative of $\LL_L'(h,\cdot)$ for fixed $h=\I_\kappa(g_0)|_L$ in the direction of the variation of $\III_\kappa|_L$ defined by $v$. The form $G^L$ is symmetric and negative semidefinite.
\end{enumerate}
\end{proposition}
\begin{proof}
(a) For $k\in(-1,-\frac12]$ let $N_{\kappa,k}(g)$ be the convex domain bounded by the surfaces of curvature $\kappa$ facing the components in $L$ and by those of curvature $k$ facing the components in $R$. The function
\[
V^*(N_{\kappa,k}(g))+\tfrac12\LL_L(\I_\kappa(g),\III_\kappa(g_0))+\tfrac12\LL_R(\I_k(g),\III_k(g_0))
\]
is bounded from below and proper as in the proof of Proposition~\ref{prop:minimumk}, since Propositions~\ref{prop:meancurvature} and~\ref{prop:lower} hold for every component and~\cite[Thm.~0.2]{Sch06} applies to different constants. By Lemmas~\ref{lem:variation} and~\ref{lem:injective} its critical points are the metrics with the same third fundamental forms as $g_0$, and by Theorem~\ref{thm:smooth} this is only $g_0$. The assertion follows for $k\to-1$ as in Section~\ref{sec:limit}.

(b) For fixed $g'$ the function $P(\cdot,g')$ is of class $C^1$, and its derivative $d_1P$ is continuous in both variables, because $dm$ and the map $(m,b)\mapsto dL_b(m)$ are continuous, also at $b=0$. By~(a) for $g_0$ and for $g$ in place of $g_0$
\[
P(g_0,g_0)-P(g,g_0)\le W(g)-W(g_0)\le P(g_0,g)-P(g,g).
\]
In a chart both bounds are equal to $-d_1P(g_0,g_0)(g-g_0)+o(|g-g_0|)$. Hence $W$ is of class $C^1$ and $dW=-d_1P(g,g)$ at $g$, and this is~\eqref{eq:dPhiJ}.

(c) Both brackets in~\eqref{eq:dPhiJ} vanish at $g_0$. The first one is a smooth function of $g$, and the derivatives with respect to the first argument of $\LL_L'$ cancel at $g_0$. The second one was treated in the proof of Lemma~\ref{lem:hessian}. Hence $d\Phi^L$ is differentiable at $g_0$ with the stated second derivative, which is symmetric, and $G^L$ is negative semidefinite by~(a).
\end{proof}

\begin{lemma}\label{lem:Dv}
Let $S\in L$. If the restriction of $D_v$ to $T\T_S$ is zero and if $v$ preserves $\I_\kappa$ on $S$ to first order, then $v$ preserves also $\III_\kappa$ on $S$ to first order, and it induces the zero vector in $T\mathcal P_S$.
\end{lemma}
\begin{proof}
We choose the parametrizations of the surfaces facing $S$ such that the variation of the metric $\I_\kappa$ is zero as a tensor. The variation of the shape operator is then a variation through Codazzi operators for a fixed metric, and it is zero by Remark~\ref{rem:linear}. By the fundamental theorem of surface theory the variation of the equivariant immersion of the universal cover into $\mathbb H^3$ is trivial, and so is that of its holonomy. The holonomy map $\mathcal P_S\to\mathcal R_S$ is a local biholomorphism.
\end{proof}

\begin{remark}\label{rem:envelope}
For $L=\emptyset$ the proof of~(b) is another proof of the dual Bonahon--Schl\"afli formula $dV^*=-\frac12dL_{b(g)}\circ dm$ from the inequality~\eqref{eq:minimum}. In the proof of~\eqref{eq:minimum} only the Schl\"afli formula for smooth boundary is used.
\end{remark}
\section{Mixed data}\label{sec:mixed}

\subsection{Proof of Theorem~\ref{thm:infinitesimal}}\label{sec:infinitesimal}
For a component $S$ of $\partial M$ and $Z\in\mathcal P_S$ let $c(Z)\in\T_S$ be the underlying conformal structure. The following statement concerns one end only.

\begin{lemma}[{\cite[Lemma~13.7]{TomR}}]\label{lem:conformal}
Let $v\in T_Z\mathcal P_S$ with $dc(v)=0$. Then $\omega(t(v),u(v))\ge0$, with equality only for $v=0$.
\end{lemma}

The proof runs as follows. By a theorem of Kawai~\cite{Kaw96}, see also~\cite[Cor.~6.11]{Lou15}, the kernel of $dc$ is a complex Lagrangian subspace for $\omega_{\C}$, and hence the form $\omega(t(v),u(v'))$ is symmetric on it. By the theorem of Scannell and Wolf~\cite{SW02} that grafting along a fixed lamination is a diffeomorphism of $\T_S$, a vector $v$ of the kernel with $t(v)=0$ is zero, and the same holds if $u(v)=t(iv)=0$. The kernel has the same real dimension as $\T_S$, so that $v\mapsto t(v)$ and $v\mapsto u(v)$ are isomorphisms from it onto $T_m\T_S$. Thus the form is non-degenerate, and its signature is constant on the connected space $\mathcal P_S$. For $b=0$ the form is computed in~\cite{TomR}, and it is positive definite.

Let $g\in\CC\setminus\F$ and let $v\in T_g\CC$ preserve $c$ on $I$, $m$ on $J$ and $b$ on $K$ to first order. We write $G_g(v,v)$ as the sum of the contributions $\omega(t(v),u(v))$ of the components of $\partial M$. For the components in $J$ we have $u(v)=0$, for those in $K$ we have $t(v)=0$ by Lemma~\ref{lem:splitting}(a), and in both cases the contribution is zero. For the components in $I$ it is non-negative by Lemma~\ref{lem:conformal}. Hence $G_g(v,v)\ge0$, and $v=0$ by Proposition~\ref{prop:definite}.\qed

\subsection{The case of equality}\label{sec:direct}
Let $g\in\F$. If the boundary of $M$ is incompressible, then $b(g)=0$. Otherwise $\partial M$ is connected, $M$ is an interval bundle over the surface $C(g)$ with non-empty boundary, and $b(g)=\pi\gamma$, where $\gamma$ consists of the simple closed curves that correspond to the components of the boundary of $C(g)$.

\begin{lemma}\label{lem:flux}
Let $\partial M$ be compressible, let $g,g_0\in\F$ with $b(g)=\pi\gamma$ and $b(g_0)=\pi\gamma_0$, and let $m=m(g)$. Then $L_{\gamma_0}(m)\ge L_\gamma(m)$, with equality only for $\gamma_0=\gamma$.
\end{lemma}
\begin{proof}
Let $\Sigma=C(g)$. The complement of $\gamma$ in $(\partial M,m)$ is the double cover of the interior of $\Sigma$ by its two sides. Almost every geodesic of $m$ is cut by $\gamma$ into arcs of finite length. They are the two lifts $a_+$ and $a_-$ of geodesic arcs $a$ in $\Sigma$ that join boundary points. Let $\nu$ be the Liouville measure on the set of these arcs $a$, and let $D(a)=a_+\cup a_-$, which is a closed curve on $\partial M$. The length of a geodesic multicurve $\delta$ is a universal multiple of the flux of the geodesic flow through $\delta$, which we can compute from the arcs. A crossing at a common endpoint of two arcs is counted with the factor $\frac12$ for each of them. The flux through $\gamma$ is $2\nu(\{a\})$, and the flux through $\gamma_0$ is $\int\#(D(a)\cap\gamma_0)\,d\nu(a)$.

The curve $D(a)$ is not contractible on $\partial M$, and it bounds the disc in $M$ that lies over $a$. We claim that every closed curve $\delta$ with these two properties crosses $\gamma_0$ at least twice. The manifold $M$ is an interval bundle over $\Sigma_0=C(g_0)$, and $\partial M\setminus\gamma_0$ is the double cover of the interior of $\Sigma_0$, whose fundamental groups inject into $\pi_1(M)$. Hence $\delta$ meets $\gamma_0$. If it crosses $\gamma_0$ once, then it projects to a closed path in $\Sigma_0$ that starts at a boundary point and is contractible. The lift of such a path to the double cover is closed, whereas $\delta$ joins the two different points over the boundary point. This is a contradiction. Thus $\#(D(a)\cap\gamma_0)\ge2$ for almost all $a$, and the inequality follows.

Let $\gamma_0\ne\gamma$. If $\gamma_0$ were a proper part of $\gamma$, then we could choose an essential arc $a$ whose endpoints lie on a component of $\gamma\setminus\gamma_0$, and $D(a)$ would not meet $\gamma_0$. Hence a component of $\gamma_0$ is not a component of $\gamma$, and it contains a geodesic segment $\beta$ in $\partial M\setminus\gamma$. Let $\alpha$ be a closed geodesic of $\Sigma$ that crosses the image of $\beta$. There is an open set of arcs $a$ that follow $\alpha$ for three periods, and for them $D(a)$ crosses $\beta$ at least three times. Hence the inequality is strict.
\end{proof}

We now determine the case of equality in Theorem~\ref{thm:minimum}. Let $\Phi(g)=V^*(g)+\frac12L_{b(g_0)}(m(g))$. If $g$ and $g_0$ are Fuchsian, then $V(C(g))=0$ and
\[
\Phi(g)-\Phi(g_0)=\Phi(g)=\tfrac12\bigl(L_{b(g_0)}(m(g))-L_{b(g)}(m(g))\bigr).
\]
For incompressible boundary this is zero, and $b(g)=b(g_0)=0$. For compressible boundary it is zero if and only if $b(g)=b(g_0)$, by Lemma~\ref{lem:flux}. It remains to show that $\Phi(g_1)=\Phi(g_0)$ and $g_1\ne g_0$ imply that $g_0$ and $g_1$ are Fuchsian.

Let $g_0\notin\F$. By Lemma~\ref{lem:hessian} and Proposition~\ref{prop:definite} the Hessian of $\Phi$ at $g_0$ is positive definite. There are a compact ball $U\subset\CC$ around $g_0$, in a chart, with $g_1\notin U$, and $\delta>0$ such that $\Phi\ge\Phi(g_0)+3\delta$ on $\partial U$. For $k$ close to $-1$ the function $\Phi_k$ is at least $\Phi(g_0)+2\delta$ on $\partial U$ and at most $\Phi(g_0)+\delta$ at $g_0$ and at $g_1$, since $\Phi_k\to\Phi$ uniformly on compact sets. As $\Phi_k$ is smooth and proper, the mountain pass theorem gives a critical point of $\Phi_k$ with a value of at least $\Phi(g_0)+2\delta$. This contradicts the fact that $g_0$ is the only critical point of $\Phi_k$, which was shown in the proof of Proposition~\ref{prop:minimumk}.

Let $g_0\in\F$, so that $\Phi(g_0)=V(C(g_0))=0$, and suppose that $g_1\notin\F$. Since $g_1$ is a minimum of $\Phi$, equation~\eqref{eq:dPhicore} gives $(dL_{b(g_1)}-dL_{b(g_0)})\circ dm_{g_1}=0$. The map $dm_{g_1}$ is onto by~\cite[Thm.~1.2]{DS26}, and $b\mapsto dL_b(m)$ is a bijection from $\ML$ onto the cotangent space at $m$; see~\cite[Thm.~5.2]{Thu98} and~\cite[Lemma~2.3]{KS09}. Hence $b(g_1)=b(g_0)$ and $\Phi(g_1)=V(C(g_1))>0$, a contradiction.\qed

\subsection{Metrics and laminations}\label{sec:metriclam}
\begin{proof}[Proof of Theorem~\ref{thm:main} for $I=\emptyset$]
Let $g$ and $g'$ have the same metric $m$ on $J$ and the same lamination $b$ on $K$. For every component the contributions to the two sides of~\eqref{eq:monotone} with $g_0=g'$ are equal. Hence equality holds in~\eqref{eq:monotone} and therefore in~\eqref{eq:minimum}. By Theorem~\ref{thm:minimum} we have $g=g'$, or both metrics are Fuchsian and $b(g)=b(g')$. In the second case let $J\ne\emptyset$. If $\partial M$ is incompressible, then $m$ on one component determines the Fuchsian metric. If $\partial M$ is compressible, then it is connected, and $m(g)=m(g')$ and $b(g)=b(g')$. Since the projective structure at infinity is determined by $m$ and $b$, we obtain $g=g'$.
\end{proof}

\subsection{Constant curvature}\label{sec:smoothmixed}
We now prove a version of Theorem~\ref{thm:main} for surfaces of constant curvature. For incompressible boundary it is due to Chen and Schlenker~\cite[Lemma~4.1]{CS22}. For a component $S$ of $\partial M$ let $\T_S^*\subset\T_S$ be the set of the metrics for which all closed geodesics that are contractible in $M$ are longer than $2\pi$, after rescaling to the curvature $k^*$. For incompressible boundary $\T_S^*=\T_S$. By~\cite[Thm.~0.2]{Sch06} the map $\III_k$ is a homeomorphism from $\CC$ onto the product of the sets $\T_S^*$.

\begin{theorem}\label{thm:smoothmixed}
Let $k\in(-1,-\frac12]$, and let $I\sqcup J\sqcup K$ be the set of components of $\partial M$. The map
\[
\Psi_k(g)=\bigl(c(g)|_I,\ \I_k(g)|_J,\ \III_k(g)|_K\bigr)
\]
is a diffeomorphism from $\CC$ onto $\T_I\times\T_J\times\prod_{S\in K}\T_S^*$.
\end{theorem}
\begin{proof}
The product of the sets $\T_S^*$ over all components of $\partial M$ is the image of the injective continuous map $\III_k$ and is open in $\T$ by invariance of domain. Hence every $\T_S^*$ is open, and so is the target. It is connected and simply connected, because each $\T_S^*$ is a retract of the cell $\CC$. It is enough to show that $\Psi_k$ is a proper local diffeomorphism.

\emph{Proper.} Let the data of a sequence $g_j$ converge in the target, and let $h_j=\I_k(g_j)$, $h_j^*=\III_k(g_j)$. On a component $S\in K$ the metrics $h_j^*$ converge in $\T_S^*$. There is $\mu>2\pi$ with $\ell_{h_j^*}(c)\ge\mu$ for all meridians $c$ and all large $j$. Since the integral of $H$ over $S$ is $\LL_S(h_j,h_j^*)$, Propositions~\ref{prop:meancurvature} and~\ref{prop:lower} give an upper bound for $\LL_S(h_j,h^*_j)$, as in the proof of~\eqref{eq:properness}. Let $\hat h_j$ and $\hat h_j^*$ be the hyperbolic metrics homothetic to $h_j$ and $h_j^*$. By the formula for $j(\hat h,\hat h^*)$ in the proof of Lemma~\ref{lem:limit} there are conformal structures $c_j$ on $S$ for which the energies of the harmonic maps to $(S,\hat h_j)$ and to $(S,\hat h^*_j)$ are bounded. For a simple closed curve $a$ let $\operatorname{Ext}_c(a)$ be its extremal length. If $f\colon(S,c)\to(S,h')$ is homotopic to the identity and has energy $E$, then the metric $|df|^2$ on $(S,c)$ has area $2E$, and hence $\ell_{h'}(a)^2\le2E\operatorname{Ext}_c(a)$. Since the $\hat h_j^*$ stay in a compact set, their extremal lengths are at most a constant times the squares of their hyperbolic lengths. Hence the quotients $\operatorname{Ext}_{\hat h_j^*}(a)/\operatorname{Ext}_{c_j}(a)$ are bounded uniformly in $a$ and $j$, and by Kerckhoff's formula for the Teichm\"uller distance~\cite{Ker80} the $c_j$ stay in a compact set. The same inequality for $\hat h_j$ shows that the $\hat h_j$-length of every simple closed curve is bounded, and the $h_j$ stay in a compact set; see also~\cite{Wol89}. On a component $S\in J$ the metrics $h_j$ converge. Then the numbers $W_c$ of the short meridians are bounded, and by Proposition~\ref{prop:meancurvature} so is $\LL_S(h_j,h_j^*)$. Since $\tr(B^{-1})\det B=\tr B$, this is up to a factor a symmetric function of the two metrics, and the $h_j^*$ stay in a compact set. The first and the third fundamental form determine the projective structure at infinity of the end, continuously. In both cases $c(g_j)|_S$ stays in a compact set. The same holds by assumption for the components in $I$, and the theorem of Ahlfors and Bers implies that the $g_j$ stay in a compact set.

\emph{Local diffeomorphism.} The dimensions agree. Let $v\in T_g\CC$ preserve $c$ on $I$, $\I_k$ on $J$ and $\III_k$ on $K$ to first order. We apply Proposition~\ref{prop:domains} with $g_0=g$, $\kappa=k$, $L=J\cup K$ and $R=I$. In $G^L(v,v)$ the contribution of the components in $J$ is zero because $\I'_k(v)=0$, and that of the components in $K$ is zero because $D_v$ depends only on the variation of $\III_k$. The contribution of the components in $I$ is non-negative by Lemma~\ref{lem:conformal}. As $G^L$ is negative semidefinite, $G^L(v,v)=0$. By Lemma~\ref{lem:conformal} the vector $v$ is trivial on the ends in $I$, and it belongs to the kernel of $G^L$. Hence $D_v(\I_k'(v')|_L)=0$ for all $v'$, and $D_v=0$, because $\I_k$ is a diffeomorphism. By Lemma~\ref{lem:Dv} the variation of $\III_k$ is zero on $J$. It is zero on $K$ by assumption, and on $I$ because $v$ is trivial there. Therefore $v$ preserves $\III_k$ on all of $\partial M$, and $v=0$ by the infinitesimal version of~\cite[Thm.~0.2]{Sch06}, which is~\cite[Lemma~6.10]{Sch06}.
\end{proof}

\subsection{The general case}\label{sec:general}
We now prove Theorem~\ref{thm:main}. The case $I=\emptyset$ has been treated, and for $J=K=\emptyset$ the statement is the theorem of Ahlfors and Bers. We may therefore assume that $\partial M$ has at least two components. For the later use we only suppose $I\cup J\ne\emptyset$. Consider the map
\[
\Psi\colon\CC\to\T_I\times\T_J\times\ML_K,\qquad\Psi(g)=\bigl(c(g)|_I,\,m(g)|_J,\,b(g)|_K\bigr).
\]
It is continuous, and both spaces are manifolds of the same dimension.

\begin{lemma}\label{lem:index}
Let $g_0\in\CC\setminus\F$. Then $g_0$ is an isolated point of its fibre, and the local degree of $\Psi$ at $g_0$ is $1$ or $-1$.
\end{lemma}
\begin{proof}
We use a trivialization of the bundle $T^*\T_K$ near $m(g_0)|_K$ and put
\[
\Psi^\#(g)=\bigl(c(g)|_I,\ m(g)|_J,\ dL_{b(g)}(m(g))|_K-dL_{b(g_0)}(m(g))|_K\bigr).
\]
This is a $C^1$ map, and by the proof of Lemma~\ref{lem:hessian} its derivative at $g_0$ sends $v$ to $dc(v)$ on $I$, to $u(v)$ on $J$ and to $\omega(t(v),\cdot)$ on $K$. By Lemma~\ref{lem:splitting}(a) and Theorem~\ref{thm:infinitesimal} it is injective. Hence $\Psi^\#$ is a diffeomorphism from a ball $U$ around $g_0$ onto its image. For $m\in\T_K$ near $m(g_0)|_K$ the map $E_m(b)=dL_b(m)-dL_{b(g_0)}(m)$ is a homeomorphism from $\ML_K$ onto a vector space, which depends continuously on $m$ and vanishes only at $b(g_0)|_K$. The third component of $\Psi^\#(g)$ is $E_{m(g)}(b(g))$. In a chart let $m_s$, $0\le s\le1$, be the segment from $m(g)|_K$ to $m(g_0)|_K$. The maps with the first two components of $\Psi$ and the third component $E_{m_s}(b(g))$ form a homotopy, and the points at which they take the value $(c(g_0),m(g_0),0)$ do not depend on $s$. For $s=0$ this is only $g_0$. For $s=1$ the map is the composition of $\Psi$ and a homeomorphism. Hence $g_0$ is the only point of its fibre in $U$, and the degree of $\Psi$ at $g_0$ is that of $\Psi^\#$ up to the sign.
\end{proof}

Suppose now that $\Psi(g)=\Psi(g')=y$ and $g\ne g'$. If $M$ is an interval bundle and both metrics are Fuchsian, then $\partial M$ has two components and is incompressible, and $c$ or $m$ on one component determines the Fuchsian metric, a contradiction. Suppose first that $g,g'\notin\F$. We choose disjoint closed balls $U$ and $U'$ around $g$ and $g'$ that contain no other point of $\Psi^{-1}(y)$. For $k\in(-1,-\frac12]$ let $\beta_k(g)\in\ML$ be the image of $\III_k(g)$ under the homeomorphism from $\T$ onto $\ML$ in~\cite[Def.~4.1 and Lemma~4.2]{DS24}, which acts on every component separately, and let $\widehat\Psi_k=(c|_I,\I_k|_J,\beta_k|_K)$. By~\cite[Lemmas~2.3 and~4.3]{DS24} and Section~\ref{sec:ksurfaces} the maps $\widehat\Psi_k$ converge to $\Psi$ for $k\to-1$, uniformly on compact sets. For $k$ close to $-1$ the degree of $\widehat\Psi_k$ over $y$ is therefore $\pm1$ on $U$ and on $U'$, and $y$ has preimages in both balls. But $\widehat\Psi_k$ is injective by Theorem~\ref{thm:smoothmixed}, a contradiction.

Suppose finally that $g\notin\F$ and $g'\in\F$. By Lemma~\ref{lem:index} the image of a neighbourhood of $g$ under $\Psi$ contains a neighbourhood of $y$. Since $\CC\setminus\F$ is dense in $\CC$, there are $g'_j\to g'$ with $g_j'\notin\F$, and $\Psi(g_j')\to y$. For large $j$ there are points $g_j$ close to $g$ with $\Psi(g_j)=\Psi(g'_j)$ and $g_j\notin\F$. This contradicts the first case.\qed

\begin{corollary}\label{cor:open}
If $I\cup J\neq\emptyset$, then $\Psi$ is a homeomorphism from $\CC$ onto an open subset of $\T_I\times\T_J\times\ML_K$.
\end{corollary}
\begin{proof}
The map $\Psi$ is continuous and injective by Theorem~\ref{thm:main}, and invariance of domain applies.
\end{proof}

For $K\ne\emptyset$ and incompressible boundary the image was studied by Lecuire~\cite{Lec06}, as described in the introduction. If only laminations are prescribed, the map $b$ is proper onto its image~\cite[Thm.~1.1]{Lec25}.

\begin{proof}[Proof of Theorem~\ref{thm:param}]
Let $K=\emptyset$. By Corollary~\ref{cor:open} it remains to show that $\Psi$ is proper. Let $\Psi(g_j)$ stay in a compact set. On the components in $J$ the metrics $m(g_j)$ stay in a compact set, and the widths $W_c$ of the collars of the meridians of length at most $1$ are bounded. By~\eqref{eq:bendingbound}, which holds for every component, the lengths of $b(g_j)$ in $m(g_j)$ are bounded, and $b(g_j)$ stays in a compact subset of $\ML_J$. The conformal structure at infinity is obtained from $m$ and $b$ by grafting and depends continuously on them. Hence $c(g_j)$ stays in a compact set, on $J$ as well as on $I$, and by the theorem of Ahlfors and Bers so do the $g_j$. The map $\Psi$ is thus open and closed, and hence onto. It is of class $C^1$ by~\cite[Thm.~1]{Bon98}, and its differential is an isomorphism at all $g\in\CC\setminus\F$ by Theorem~\ref{thm:infinitesimal}.
\end{proof}
\section{Surfaces of constant curvature on one side}\label{sec:constant}

Let $J\sqcup K$ be the set of the components of $\partial M$. We fix $\kappa\in(-1,0)$ and prescribe the metric of the surface of constant curvature $\kappa$ that faces a component in $J$, and the bending lamination on the components in $K$.

\begin{theorem}\label{thm:constant}
Let $J\neq\emptyset$, and let $g,g'\in\CC$ have the same metrics $\I_\kappa$ on $J$ and the same bending laminations on $K$. Then $g=g'$.
\end{theorem}

For $M=S\times[0,1]$ this answers a special case of Question~0.1 in~\cite{Mes23}. There the domain is bounded by a surface with a given metric of curvature greater than $-1$, or with a given third fundamental form, and by a boundary component of the convex core. Existence is part of~\cite[Thm.~A]{Mes23}.

\begin{proof}
If $K=\emptyset$, the statement is contained in Theorem~\ref{thm:smooth}. We may thus assume that $\partial M$ has at least two components.

Let $g_0\notin\F$, and suppose that $v\in T_{g_0}\CC$ preserves $\I_\kappa$ on $J$ and $b$ on $K$ to first order. We apply Proposition~\ref{prop:domains} with $L=J$ and $R=K$. We have $G^L(v,v)=0$, and $v$ belongs to the kernel of the semidefinite form $G^L$. Since $t(v)|_K=0$, this means $D_v(\I'_\kappa(v')|_J)=0$ for all $v'$, and $D_v=0$, because $\I_\kappa$ is a diffeomorphism. By Lemma~\ref{lem:Dv} the vector $v$ is trivial on the ends in $J$, and $u(v)|_J=0$. With $t(v)|_K=0$ we obtain $G_{g_0}(v,v)=0$ and $v=0$ by Proposition~\ref{prop:definite}.

The global statement follows as in Section~\ref{sec:general}. In Lemma~\ref{lem:index} we replace the first two components of $\Psi$ and $\Psi^\#$ by $\I_\kappa|_J$. The maps $(\I_\kappa|_J,\III_k|_K)$ are injective for $k\in(-1,-\frac12]$. In fact, suppose that $g$ and $g'$ have the same image. We add the inequalities that express the minimum at $g$ and at $g'$ of the function in the proof of Proposition~\ref{prop:domains}(a) for $L=J$, $R=K$ and $g_0=g$ or $g_0=g'$. The dual volumes cancel, and as in~\eqref{eq:monotone} the remaining terms on the two sides are equal for every component. Hence equality holds in both inequalities, and $g=g'$ because each minimum is unique. If both metrics are Fuchsian, then $\I_\kappa$ on one side determines them.
\end{proof}

\begin{remark}\label{rem:third}
We do not know whether the corresponding statement holds for the third fundamental form of a surface of constant curvature on $J$ and bending laminations on $K$, or for metrics of variable curvature on $J$. In the first case the argument would need an inequality for one end, as in Lemma~\ref{lem:conformal}. In the second case the space of metrics has infinite dimension.
\end{remark}
\section*{Acknowledgements}
Generative AI tools were used to write code, run analyses and draft text; the author directed the work and takes full responsibility for its content.
\bibliographystyle{amsplain}
\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}

\end{document}